\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=16.05cm,textheight=25.0cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Radius-dependent harmonic corrections to Riesz transforms on asymptotically conic manifolds},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={Riesz transform, asymptotically conic manifold, harmonic annihilation, critical exponent}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Harmonic corrections to Riesz transforms]{Radius-dependent harmonic corrections to Riesz transforms on asymptotically conic manifolds}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\begin{document}
\begin{abstract}
For smooth complete manifolds of dimension at least three with finitely many asymptotically conic ends, we construct a single radius-dependent correction built from the sublinear global harmonic modes such that the corrected Riesz transform is bounded on every finite strong $L^p$, on the full indicated range of radial power weights, and from $L^1$ to weak $L^1$. At each positive sublinear critical exponent $p=n/(1-\alpha)$, no fixed finite-dimensional space of strong $L^p$ corrections suffices: the distance of normalized test outputs from that space grows at least as $(\log R)^{1/p}$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
On a complete Riemannian manifold the $L^2$ energy identity relates the gradient of a function to the square root of the nonnegative Laplacian. Extending the corresponding Riesz-transform bound to other exponents provides a comparison of differential and spectral descriptions of first-order regularity. Unlike the Euclidean case, the admissible range can depend on the geometry of the ends. For manifolds of dimension $n\ge3$ with several Euclidean ends, Carron, Coulhon and Hassell \cite{CCH} proved boundedness precisely for $1<p<n$. The asymptotically conic setting allows further obstructions arising from angular eigenfunctions. Guillarmou and Hassell \cite{GH} determine the sharp range in the one-ended case in terms of the first positive eigenvalue of the cross-section and establish the obstruction at $p=n$ when there is more than one end. He \cite[Problem~8.2]{He} asks whether subtracting end-separating harmonic gradients and global gradients with prescribed angular asymptotics can restore boundedness for every $2<p<\infty$, including the critical exponent $n/(1-\alpha)$ of a sublinear mode. His harmonic annihilation identity is central to the formulation. We construct the correction using fixed compactly supported coefficient functionals and a ratio cutoff, rather than a separate finite-rank operator for each $p$.

Let $(M,g)$ be complete, smooth and connected, $n=\dim M\ge3$, with finitely many ends. On each end, outside a common compact set, the metric is
\[
 g=ds^2+s^2h_i(1/s),\qquad s>s_0,
\]
where $h_i$ is a smooth family of metrics up to $0$ on a closed connected $(n-1)$-manifold $Y_i$. Extend $s$ to a smooth positive function at least one on $M$. Write $L=d^*d$ for the nonnegative scalar Laplacian and $\mathcal R=dL^{-1/2}$. All norms of one-forms are taken with their Riemannian metric. If $\phi_a$ is a real normalized eigenfunction on one $Y_i$, extend it by zero to the other sections and define
\[
 \Delta_{h_i(0)}\phi_a=\lambda_a\phi_a,\qquad
 \alpha_a(\alpha_a+n-2)=\lambda_a,\quad \alpha_a\ge0.
\]
Choose a real orthonormal basis in each eigenspace. Let $I$ be the finite set of all indices with $\alpha_a<1$. Each end contributes one zero mode.
The model degree $0<\alpha<1$ singles out $p=n/(1-\alpha)$: the gradient of $s^\alpha\phi_a$ has scale $s^{\alpha-1}$ and its $p$-th power has radial integral proportional to $\int ds/s$ at this exponent. A correction in a fixed strong-$L^p$ subspace therefore differs in nature from an input-dependent radial truncation. Our two theorems establish a common correction for the full stated range of exponents and the quantitative obstruction to a fixed finite-dimensional correction at these critical exponents.

\begin{theorem}\label{thm:main}
There exist smooth real global harmonic functions $H_a$, $a\in I$, with $s^{-\alpha_a}H_a\to\phi_a$ on all ends, and smooth compactly supported real functions $\psi_a$ such that the following operator gives a simultaneous correction. Define $b_a=L^{-1/2}\psi_a$ and choose a smooth cutoff $\chi=1$ on $[0,1/32]$ and $\chi=0$ on $[1/16,\infty)$, with $0\le\chi\le1$. Put
\[
 Af(x)=\sum_{a\in I}dH_a(x)\int_M
 \chi\left(\frac{s(x)}{s(y)}\right)b_a(y)f(y)\,d\mu(y).
\]
For every $f\in C_c^\infty(M)$,
\begin{equation}\label{eq:weighted}
 \|(\mathcal R-A)f\|_{L^p(s^\beta d\mu)}
 \le C_{p,\beta,M}\|f\|_{L^p(s^\beta d\mu)},\qquad
 1<p<\infty,\quad -n<\beta<n(p-1).
\end{equation}
For unweighted measure the operator is of weak type $(1,1)$, and its strong norm for $p\ge2$ is at most $C_Mp$. The correction can alternatively use $d_x\{H_a(x)\chi(s(x)/s(y))\}$ in place of $dH_a(x)\chi(s(x)/s(y))$. For $2<p<\infty$, the zero-mode gradient terms in the first formula may instead be subtracted without the cutoff.
\end{theorem}
\begin{theorem}\label{thm:obst}
Fix any degree $0<\alpha<1$ in the section spectra and put $p=n/(1-\alpha)$. There are smooth functions $f_R$, supported in $R<s<2R$ in a single end, with $\|f_R\|_p\asymp1$, such that, for every fixed finite-dimensional subspace $Z\subset L^p(T^*M)$,
\begin{equation}\label{eq:obst}
 \inf_{z\in Z}\|\mathcal R f_R-z\|_p\ge c_Z(\log R)^{1/p}
\end{equation}
for all sufficiently large $R$. When $Z$ contains the span of all strictly lower degree harmonic gradients constructed below, a matching upper bound holds.
\end{theorem}
Theorem~\ref{thm:obst} excludes approximation by any fixed finite-dimensional subspace of strong $L^p(T^*M)$ at the indicated critical exponents, explaining the role of the radius-dependent correction in Theorem~\ref{thm:main}. The metric hypotheses are those of \cite[(1.1)]{GH} for the scalar Laplacian.

Section~\ref{sec:kernel} derives the kernel bounds used to construct the global modes in Section~\ref{sec:modes}. The fixed-coefficient expansion in Section~\ref{sec:exp} yields the corrected kernel estimates in Section~\ref{sec:corr}; the dyadic estimates in Section~\ref{sec:dyadic} prove Theorem~\ref{thm:main}. Section~\ref{sec:obst} proves the critical obstruction.

\section{Heat and resolvent kernel estimates}\label{sec:kernel}
On every fixed-ratio annulus, rescaling lengths by $s^{-1}$ gives uniformly controlled smooth metric charts and volume density bounded above and below. Compact regions have finite such covers. Consequently $\mu(B(x,r))\asymp r^n$ uniformly in $x,r$: if $r\ll s(x)$ use a local rescaled chart, if $r\asymp s(x)$ use a smaller chart for the lower estimate and the volume of $\{s<Cs(x)\}$ for the upper, and if $r\gg s(x)$ take a subball of radius comparable to $r$ in a radial segment and use $\{s<Cr\}$ for the upper estimate. The last containment follows from the bounded gradient of $s$.

By \cite[Proposition~2.1]{GHS}, the classical Sobolev inequality
\[
 \|u\|_{2n/(n-2)}^2\le C\|du\|_2^2
\]
holds on these manifolds without a nontrapping assumption. Interpolate $L^2$ between $L^1$ and $L^{2n/(n-2)}$ to obtain $\|u\|_2^{2+4/n}\le C\|du\|_2^2\|u\|_1^{4/n}$. For $u=e^{-tL}f$ the derivative of $\|u\|_2^2$ is $-2\|du\|_2^2$, and $\|u\|_1\le\|f\|_1$. Integration of this differential inequality gives the $L^1\to L^2$ norm at most $Ct^{-n/4}$. Self-adjointness and the semigroup property yield the $L^1\to L^\infty$ bound $Ct^{-n/2}$. The Davies--Gaffney estimate follows by differentiating $\|e^\Phi e^{-tL}f\|_2^2$ for real Lipschitz $\Phi$: completing the square gives the derivative bounded by $2\|d\Phi\|_\infty^2$ times that squared norm. Choosing a truncated distance function multiplied by a scalar and optimizing the scalar yields the off-diagonal $L^2$ bound. The Gaussian upper estimate of \cite{CS} now gives
\begin{equation}\label{eq:gauss}
 p_t(x,y)\le Ct^{-n/2}\exp(-c d(x,y)^2/t).
\end{equation}
For $D=d(x,y)>0$, write $G(x,y)$ and $U(x,y)$ for the integral kernels of $L^{-1}$ and $L^{-1/2}$, respectively. Integrating \eqref{eq:gauss} with $dt$ or $dt/\sqrt{\pi t}$ and substituting $v=D^2/t$ gives
\begin{equation}\label{eq:basic}
 |G(x,y)|\le CD^{2-n},\qquad |U(x,y)|\le CD^{1-n},\qquad
 |L_xU(x,y)|\le CD^{-1-n}.
\end{equation}
For the last estimate, $L_x p_t=-\partial_t p_t$, and time integration by parts away from the diagonal gives the integral with weight $-(2\sqrt\pi)^{-1}t^{-3/2}$. The boundary terms vanish by \eqref{eq:gauss}. For compactly supported smooth inputs the spectral definition of $L^{-1/2}$ is legitimate in $L^2$: the long-time integral for its squared norm is bounded by $C\|f\|_1^2\int_1^\infty t^{-n/2}dt$, and the short-time integral by $\|f\|_2^2$. Below, Green potentials are defined by integrating the kernel $G(x,y)$ against the specified sources.

If $D\le C_0s(x)$, interior parabolic derivative estimates give
\begin{equation}\label{eq:deriv}
 |d_xU(x,y)|\le C D^{-n}.
\end{equation}
Indeed, use a parabolic cylinder of spatial radius $c_0\min(D,\sqrt t)$ and time length its square, in a uniformly rescaled chart. The constant $c_0$ is small enough that the cylinder stays a distance at least $D/2$ from $y$ and its time coordinate is comparable to $t$. Each spatial derivative costs the reciprocal radius, so its heat estimate is bounded by $Ct^{-n/2}\min(D,\sqrt t)^{-1}e^{-cD^2/t}$. Integrate against $dt/\sqrt{\pi t}$, splitting at $D^2$, to obtain \eqref{eq:deriv}. If also $D\le C_0s(y)$, an additional spatial derivative in either variable has the bound $CD^{-n-1}$. For mixed derivatives first differentiate in one variable on a smaller time cylinder and then in the other, using symmetry and retaining a time window for the second estimate. These are the standard uniformly elliptic interior estimates in the rescaled coordinates.

\section{Global realization of the low degrees}\label{sec:modes}
Using \eqref{eq:basic}, we construct global harmonic functions with prescribed model asymptotics, including degree-one auxiliary directions. Write $J=\{a:\alpha_a\le1\}$. For $a\in J$ put $W$ equal to a smooth radial cutoff of $s^{\alpha_a}\phi_a$ on the specified end, zero on other ends. Write $\alpha=\alpha_a$. For $0<\alpha<1$, $LW=O(s^{\alpha-3})$, since the rescaled metric and its derivatives differ from the exact cone by $O(s^{-1})$, and the exact cone Laplacian annihilates the power. For $\alpha=0$, the source is compactly supported. If $\alpha=1$, the first metric correction is $LW=s^{-2}b(\theta)+O(s^{-3})$. With $\bar b$ the mean of $b$ on the section, the function $-b+\bar b$ is orthogonal to the kernel of $\Delta_{h_i(0)}$, which consists of constants because $Y_i$ is closed and connected. The elliptic Fredholm alternative and regularity give a smooth solution of $\Delta_{h_i(0)}B=-b+\bar b$. Add to $W$ the same radial cutoff of
\[
 \frac{\bar b}{n-2}\log s+B(\theta).
\]
The nonnegative cone Laplacian applied to $\log s$ is $-(n-2)s^{-2}$, which cancels the mean source; the angular function cancels its mean-zero part. The new source is $O(s^{-3})$. The radial derivatives of the logarithm contain no logarithmic factor and the metric correction to its radial Laplacian is $O(s^{-3})$.

Set $H_a=W-G(LW)$. The potential converges absolutely by \eqref{eq:basic}: for $S=s(x)$, split into $s(y)<S/2$, $S/2\le s(y)\le2S$, and $s(y)>2S$. For $0<\alpha<1$, the inner contribution is bounded by
\[
 CS^{2-n}\left(1+\int_1^S t^{n+\alpha-4}dt\right)
 \le C S^{\alpha-1},
\]
using $n+\alpha-3>0$. The middle contribution is bounded by $CS^{\alpha-3}\int_{B(x,CS)}d(x,y)^{2-n}d\mu(y)\le CS^{\alpha-1}$ by annular summation. The outer is at most $C\int_{2S}^\infty t^{\alpha-2}dt\le CS^{\alpha-1}$. For the corrected degree-one source the corresponding bounds give $O(S^{-1}\log(2S))$; the zero-mode potential is $O(S^{2-n})$. The tail tends locally uniformly to zero as the source is truncated farther out. Since the truncated Green potentials solve their Laplace equations, the limit solves the full equation distributionally, and interior regularity gives $LH_a=0$.

Applied to the potential on a rescaled smaller ball, the interior estimate $s|dv|\le C(\sup|v|+s^2\sup|Lv|)$ gives an extra inverse radius for its differential. In particular, the mode bounds are
\begin{equation}\label{eq:mode}
 \begin{split}
 |dH_a|&\le Cs^{1-n}\quad(\alpha_a=0),\\
 |H_a|+s|dH_a|&\le Cs^{\alpha_a}\quad(a\in J).
 \end{split}
\end{equation}
On every fixed positive annulus at scale $R$, $R^{-\alpha_a}H_a(Rt,\theta)$ converges in $C^1$ to $t^{\alpha_a}\phi_a$ on its designated end and to zero on other ends. For degree one the logarithm divided by $R$ tends to zero together with its rescaled derivative. This proves simultaneous realization, including the zero modes on each end.

\section{A fixed-coefficient harmonic expansion}\label{sec:exp}
Let $\Omega_R=\{s<R\}$ and choose
\[
 1<\gamma<\min(2,\inf\{\alpha_a:\alpha_a>1\}).
\]
The choice of $\gamma$ places it strictly between the removed degrees and the next degree in the cone spectra. The remainder gains a power $(s/R)^\gamma$ in the value estimate and $(s/R)^{\gamma-1}/R$ in the derivative estimate, relative to $M_R$. The expansion below uses fixed compactly supported coefficient functionals, independent of the working radius.
\begin{lemma}\label{lem:exp}
There exist fixed compactly supported smooth $\psi_a$, $a\in J$, with $\ell_a(H_b)=\delta_{ab}$ for $\ell_a(u)=\int u\psi_a\,d\mu$, such that for sufficiently large $R$, every smooth solution in $\Omega_R$ with finite
$M_R=\sup_{\Omega_R}|u|+R^2\sup_{\Omega_R}|Lu|$ satisfies
\begin{align}
 |\ell_a(u)|&\le C R^{-\alpha_a} M_R,\notag\\
  |w|+s|dw| &\le C(s/R)^\gamma M_R\qquad(s<R/4).\label{eq:expand}
\end{align}
where $w=u-\sum_{a\in J}\ell_a(u)H_a$.
\end{lemma}
\begin{proof}
The Poisson maximum estimate
\begin{equation}\label{eq:max}
 \sup_{\Omega_S}|u|\le\sup_{\partial\Omega_S}|u|
     +CS^2\sup_{\Omega_S}|Lu|
\end{equation}
follows by comparison with the nonnegative potential of $1_{\Omega_S}|Lu|$, because $\Omega_S$ lies in a ball of radius $CS$ and integration of $G$ there is bounded by $CS^2$ uniformly in the observation point. This comparison applies to $u$ and $-u$. All sufficiently large $S$ are regular section radii.

On the disjoint model cones $0<t<1$, any harmonic function bounded by one has expansion $v=\sum_b a_bt^{\alpha_b}\phi_b$. Indeed projection onto each angular eigenfunction gives the radial Euler equation, whose negative-root solution is excluded by boundedness; $n\ge3$. Parseval at $t=1/2$ gives $\sum |a_b|^22^{-2\alpha_b}\le C$. After removing the modes in $J$, the angular $L^2$ norm at $t\asymp\theta$ is bounded by $C\theta^{\alpha_*}$, where $\alpha_*$ is the next degree above one; this follows by multiplying each squared coefficient at $1/2$ by $(2t)^{2\alpha_b}$. The rescaled interior mean-square bound converts this to the same pointwise bound on radius $\theta$, using a fixed-ratio annulus. The finitely many coefficients for $J$ have modulus bounded by a fixed $B/2$. Choose $0<\theta<1/8$ small so that $C\theta^{\alpha_*}<\theta^\gamma/4$.

There are $\epsilon>0$ and $S_*>1$ with the following one-step estimate: if $S\ge S_*$, $\sup_{\Omega_S}|u|\le1$ and $S^2\sup|Lu|\le\epsilon$, then some coefficients $|\widetilde b_a|\le B$ satisfy
\begin{equation}\label{eq:one}
 \sup_{\Omega_{\theta S}}\left|u-\sum_{a\in J}\widetilde b_aS^{-\alpha_a}H_a\right|\le\theta^\gamma.
\end{equation}
Otherwise select counterexamples with $S\to\infty$ and scaled right sides tending to zero. Interior elliptic estimates on each fixed positive rescaled annulus, followed by a diagonal subsequence, give local uniform convergence to a bounded harmonic function on the corresponding open cone. Its low coefficients and the convergence of the $H_a$ imply boundary error at $s=\theta S$ below $\theta^\gamma/2$ for all sufficiently large elements of the subsequence. Each removed function is harmonic; the remaining source is unchanged. Formula \eqref{eq:max} bounds the interior error by this boundary error plus $C\theta^2S^2\sup|Lu|$, contradicting failure.

Normalize $u$ by a fixed multiple of $M_R$ to meet the one-step conditions. Set $R_j=\theta^jR$ and subtract successively on each radius the functions supplied by \eqref{eq:one}. At step $j$ the error is bounded by $\theta^{j\gamma}$ and its scaled right side, after dividing by this factor, by $\epsilon\theta^{j(2-\gamma)}\le\epsilon$. Let $K$ be the first index with $R_K<S_*$. Each new coefficient of $H_a$ has magnitude at most $BR^{-\alpha_a}\theta^{j(\gamma-\alpha_a)}$. Summation for $0\le j<K$ bounds the final coefficient $c_a$ by $CR^{-\alpha_a}$. For $s<R_j$, the extra contribution of all coefficients from step $j$ onwards is at most
\[
 CR^{-\alpha_a}\theta^{j(\gamma-\alpha_a)} R_j^{\alpha_a}
 = C\theta^{j\gamma},
\]
by \eqref{eq:mode}. Thus the final remainder is bounded by $C(s/R)^\gamma$ on $s<R/4$ upon choosing consecutive radii bracketing $s$; if $s\le R_K$ use $1\le s$ and $\theta S_*\le R_K<S_*$. For the region between $\theta R$ and $R/4$ the initial normalized bound and the coefficient bounds give the estimate with a fixed larger constant.

The functions $H_a$ are linearly independent, by taking the highest-degree asymptotic on each end and then descending through the degrees. A finite-dimensional family independent on $M$ is independent on some compact subset: the descending subspaces of coefficients annihilating an exhausting sequence of compact sets eventually stabilize and their intersection is zero. A smooth compactly supported nonnegative weight positive on that subset therefore has invertible Gram matrix. Its inverse gives compactly supported $\psi_a$ with the asserted duality. Applying $\ell_a$ to the remainder on the fixed support yields $|\ell_a(u)-c_a|\le CR^{-\gamma}$, since the support lies in $s<R/4$ for large $R$. Replacing $c_a$ by these fixed coefficients costs at most $CR^{-\gamma}s^{\alpha_a}\le C(s/R)^\gamma$. Restore the normalization. The derivative estimate on a sufficiently small ball of radius $c s$ has source $Lu$ unchanged and gives
\[
 s|dw|\le C\left(\sup_{B(x,cs)}|w|+s^2\sup_{B(x,cs)}|Lu|\right)
 \le C(s/R)^\gamma M_R
\]
for the final remainder $w$. For points close to $R/4$, the same value estimate holds on a slightly larger inner fraction of $R$ by the initial bound; shrinking the derivative cylinder accordingly gives the displayed estimate everywhere claimed.
\end{proof}

This construction implements harmonic annihilation in the exact weak sense: for any smooth test $\varphi$ compactly supported inside the working domain,
\[
 \int\Bigl\langle d\Bigl(u-\sum_{a\in J}\ell_a(u)H_a\Bigr),d\varphi\Bigr\rangle\,d\mu
 =\int\langle du,d\varphi\rangle\,d\mu.
\]
Subtracting global harmonic functions $H_a$ preserves the equation $Lw=Lu$ at every step of the iteration.

\section{Kernel of the corrected transform}\label{sec:corr}
For fixed $y$ with $R=s(y)$ large, use $u(x)=U(x,y)$ on $\Omega_{R/2}$. The distance from $y$ on this region is bounded below by $cR$, because $s$ is uniformly Lipschitz. Formula \eqref{eq:basic} bounds $M_{R/2}$ by $CR^{1-n}$. Symmetry of $U$ and the dual functional give $\ell_a(u)=b_a(y)$; by Lemma~\ref{lem:exp},
\begin{align}
 |b_a(y)|&\le C R^{1-n-\alpha_a}\quad(a\in J),\notag\\
 \left|d_xU(x,y)-\sum_{a\in I}dH_a(x)b_a(y)\right|
 &\le CR^{-n}\qquad(s(x)<R/8).\label{eq:subtr}
\end{align}
Here the derivative error is $CR^{-n}(s(x)/R)^{\gamma-1}$, and each omitted degree-one auxiliary gradient contributes $CR^{-n}$. The coefficients $b_a$ are bounded on compact sets, since the kernel $d(x,y)^{1-n}$ is locally integrable.

Let $K(x,y)$ denote the kernel of $\mathcal R-A$ off the diagonal. If $s(x)\le s(y)/32$, formula \eqref{eq:subtr} directly gives $|K|\le Cs(y)^{-n}$. In the transition region $s(y)/32<s(x)<s(y)/16$ the partly removed terms have bound $C s(x)^{\alpha_a-1}s(y)^{1-n-\alpha_a}\le Cs(y)^{-n}$, including the zero modes by \eqref{eq:mode}. If $s(x)\ge16s(y)$ the correction vanishes and $D\asymp s(x)$, so \eqref{eq:deriv} gives $Cs(x)^{-n}$. The same bounds for bounded radii follow by separation and compactness. Thus
\begin{equation}\label{eq:twofar}
 |K(x,y)|\le C\max(s(x),s(y))^{-n}
 \quad\text{if }s(x)/s(y)\notin (1/16,16).
\end{equation}
The derivative-cutoff correction differs from $A$ by the kernel
\[
 \sum_{a\in I}H_a(x)\,d_x\!\left[\chi(s(x)/s(y))\right]b_a(y).
\]
On its support $s(y)/32\le s(x)\le s(y)/16$, the bounds $|H_a(x)|\le Cs(x)^{\alpha_a}$, $|d_x[\chi(s(x)/s(y))]|\le Cs(y)^{-1}$, and \eqref{eq:subtr} yield a bound $Cs(y)^{-n}$, since $(\alpha_a-1)+(1-n-\alpha_a)=-n$. Compact radii are covered by the boundedness of $H_a$, $ds$, and $b_a$ there. Thus the same far and neighboring-block estimates apply.

\section{Dyadic summation and weak endpoint}\label{sec:dyadic}
Let $B_j=\{2^j\le s<2^{j+1}\}$ for integers $j\ge0$. We treat neighboring pairs using local Calder\'e--Zygmund theory and spectral $L^2$ bounds, and distant pairs using \eqref{eq:twofar}.

In the blocks with $|j-k|\le4$, the correction has bounded two-way absolute kernel integrals: it is supported in a fixed separation ratio and has size at most $C2^{-nj}$, and both block volumes have order at most $2^{nj}$ up to fixed factors. The uncorrected Riesz transform has uniformly bounded strong $L^p$ and weak $(1,1)$ norms on these localized block pairs. To justify the uniformity, enlarge each annulus slightly, rescale its metric by $2^{-2j}$, and cover it by a uniformly bounded number of fixed-size smooth charts. Use input cutoffs in small charts and output cutoffs identically one on larger charts containing them. The remainder stays a fixed positive rescaled distance from the diagonal and has bounded two-way kernel integrals by \eqref{eq:deriv}. For the overlapping charts, write the output in a uniformly controlled orthonormal frame, and include the smooth density in the kernel. The size and first derivative estimates after \eqref{eq:deriv} are the standard Euclidean Calder\'on--Zygmund bounds. The $L^2$ norm of the localized operator is uniform, since $\|dL^{-1/2}\|_{2\to2}\le1$ by the spectral theorem; the cutoffs and frame operations are bounded. The classical Calder\'on--Zygmund theorem gives weak $(1,1)$ and all finite strong $L^p$ bounds, at most $Cp$ for $p\ge2$ by applying interpolation to the adjoint near $1$. For $p$ in a neighborhood of $2$, interpolate fixed bounds and $L^2$. Finite chart sums and the compact core do not change this uniformity.

On each block $s^\beta\asymp 2^{\beta j}$, with fixed comparison constants, so for neighboring weighted blocks the input and output weights are comparable. Summing the finitely many possible differences on disjoint output blocks proves the stated local weighted bounds. For the weak bound, for each fixed difference, the distribution functions on disjoint outputs sum, giving at most $C\|f\|_1/\lambda$; combining finitely many differences yields the bound.

For distant blocks, start with $N_k=\|1_{B_k}f\|_{L^p(s^\beta d\mu)}$ and put $\sigma=n+\beta$, $\tau=n-\beta/(p-1)$; both positive precisely in the asserted interval and $\sigma/p+\tau/p'=n$, where $p'=p/(p-1)$. By H\"older,
\[
 \int_{B_k}|f|\,d\mu
 \le N_k\Big(\int_{B_k}s^{-\beta/(p-1)}d\mu\Big)^{1/p'}
 \le C2^{\tau k/p'}N_k.
\]
Combining this with \eqref{eq:twofar} and $\int_{B_j}s^\beta d\mu\le C2^{\sigma j}$ shows that the output norm on $B_j$ from $B_k$ is at most
\[
 C2^{\sigma j/p}2^{-n\max(j,k)}2^{\tau k/p'}N_k
 =\begin{cases}
 C2^{-\tau(j-k)/p'}N_k,&j>k+4,\\
 C2^{-\sigma(k-j)/p}N_k,&k>j+4.
 \end{cases}
\]
Extend the sequence by zero for negative indices. Both kernels are summable; Minkowski's inequality for the sum of shifted sequences gives the distant-block $\ell^p$ bound. This establishes \eqref{eq:weighted}. For $\beta=0$ and $p\ge2$, the sum of the two geometric series is at most $Cp$. In addition, \eqref{eq:twofar} bounds the entire distant operator pointwise by $Cs(x)^{-n}\|f\|_1$. The volume estimate $\mu\{s<T\}\le CT^n$ implies weak $(1,1)$, which combined with the local bound proves the endpoint.

Finally, if one removes the cutoff from the zero-mode gradient correction, the additional kernel is bounded by $Cs(x)^{1-n}s(y)^{1-n}$ and is supported where $s(x)\gtrsim s(y)$. If $s(y)\asymp R$ and $s(x)\asymp S$, the unweighted $L^p$ block norm is at most
\[
 CS^{1-n+n/p}R^{1-n+n/p'}=CR^{2-n}(S/R)^{1-n+n/p}.
\]
For $p>2$ the exponent of $S/R$ is negative ($n\ge3$), and $R^{2-n}\le1$. Sum the resulting geometric kernel, including the fixed possible negative differences. This completes Theorem~\ref{thm:main}.

\section{The logarithmic critical obstruction}\label{sec:obst}
Fix a selected mode $\phi$ of degree $0<\alpha<1$, normalized on its section, and a nonnegative nonzero $\eta\in C_c^\infty((1,2))$. Let $F_R=\eta(s/R)\phi$ on the selected end and zero elsewhere, and $f_R=R^{\alpha-1}F_R$. At $p=n/(1-\alpha)$, the rescaled integral on the supporting annulus gives $\|f_R\|_p\asymp R^{\alpha-1+n/p}=1$. We prove that the compactly fixed coefficients detect the selected angular mode:
\begin{equation}\label{eq:detect}
 R^{\alpha_a-1}\ell_a(UF_R)\longrightarrow
 \begin{cases}
 c_\eta>0,&a\text{ is the selected index},\\
 0,&a\in J\text{ is any other index}.
 \end{cases}
\end{equation}

For each $k>0$ consider the function
\[
 V_{R,k}=R^{-2}(L+k^2/R^2)^{-1}F_R.
\]
Its global supremum is bounded by $C\min(1,k^{-2})$. Indeed the positive resolvent dominated by $G$ has integral against $|F_R|$ at most $CR^2$ uniformly in the observation point: in a ball of radius $R$ use the integral of the singular bound, and on the rest of the support use $CR^{2-n}$ times its volume $CR^n$. The $k^{-2}$ bound follows separately from the $L^\infty$ contraction of the heat semigroup and the resolvent Laplace integral. In the coordinates $s=Rt$, on each compact positive annulus the rescaled equation is
\[
 (R^2 L+k^2)V_{R,k}=F_R.
\]
Local elliptic estimates and diagonal subsequences give bounded limits on the open cones; there the equation is $(L_{\rm cone}+k^2)V=\eta(t)\phi$ on the selected cone and zero on the others. A bounded solution is unique. For the difference of two solutions, compare its positive and negative with $\varepsilon B(t)$ on truncated annuli, where
\[
 B(t)=t^{2-n}+t^2+2n/k^2.
\]
This tends to infinity at both ends, and $(L_{\rm cone}+k^2)B=k^2(t^{2-n}+t^2)\ge0$. The comparison applies for arbitrarily small $\varepsilon$ by taking the inner radius sufficiently small and the outer sufficiently large; hence the difference vanishes. It follows that the whole sequence converges on each fixed positive annulus. The zero-source cones have zero limit.

The angular projections solve the respective radial equations. By the same bounded uniqueness, all but the selected coefficient are zero. The selected coefficient $v_k$ solves
\[
 -v_k''-(n-1)t^{-1}v_k'+(\lambda t^{-2}+k^2)v_k=\eta(t).
\]
The one-dimensional maximum principle with the barrier above proves nonnegativity; the strong maximum principle and $\eta\not\equiv0$ give strict positivity. On $(0,1)$, where $\eta\equiv0$, the equation is homogeneous. The solution regular at zero is a positive multiple of
\[
 t^\alpha\sum_{l=0}^\infty c_l(k)t^{2l},\qquad c_0(k)=1,\quad
 c_l(k)=\frac{k^2c_{l-1}(k)}{2l(2\alpha+n-2+2l)}.
\]
Substituting the power series in the homogeneous equation gives this recurrence term by term; its successive ratios are $O(l^{-2})$ so the series and its derivatives converge on compact positive intervals. A second solution is obtained from the first, $w$, by reduction of order: $w(t)\int^t \xi^{1-n}w(\xi)^{-2}\,d\xi$ has leading order $t^{-(n-2)-\alpha}$ and is excluded by boundedness. Thus $t^{-\alpha}v_k(t)$ tends to a finite strictly positive limit as $t\downarrow0$; all the series coefficients are positive, so for $0<t\le1/2$ this ratio is bounded by $2^\alpha v_k(1/2)\le C\min(1,k^{-2})$ (the projection norm contributes a fixed constant).

For $L^{-1/2}$ use the spectral identity
\[
 L^{-1/2}=\frac2\pi\int_0^\infty (L+\tau^2)^{-1}d\tau,
\]
which follows by integrating $(\lambda+\tau^2)^{-1}$ for every $\lambda>0$; the integral also holds for compactly supported inputs by positive heat integration applied separately to their positive and negative parts. With $\tau=k/R$, dominated convergence using the uniform bound above yields, on fixed positive annuli,
\[
 R^{-1}(UF_R)(Rt,\theta)\longrightarrow
 \frac2\pi\phi(\theta)\int_0^\infty v_k(t)dk
\]
on the selected cone and zero elsewhere. The bound is integrable in $k$; the same holds for $t^{-\alpha}v_k(t)$ when $t\le1/2$. Another application of dominated convergence gives the positive leading coefficient $c_\eta t^\alpha+o(t^\alpha)$ of the selected angular projection as $t\downarrow0$.

On $\Omega_{R/2}$, separation from the source support and \eqref{eq:basic} give $|UF_R|\le CR$ and $|LUF_R|\le CR^{-1}$. By Lemma~\ref{lem:exp}, the coefficients $R^{\alpha_a-1}\ell_a(UF_R)$ are bounded. On any convergent coefficient subsequence, let their limits be $d_a$. The expansion estimate evaluated at $s=Rt$ for fixed $0<t<1/8$ yields
\[
 \lim_{R\to\infty}R^{-1}(UF_R)(Rt,\theta)
 =\sum_{a\in J}d_at^{\alpha_a}\phi_a(\theta)+O(t^\gamma),
\]
where the bound on the remainder is uniform in $t$. Pair with each angular eigenfunction: orthogonality separates the individual coefficients, and dividing by $t^{\alpha_a}$ makes the error tend to zero because $\gamma>1$. Letting $t\downarrow0$ now gives exactly the limits in \eqref{eq:detect}. Since every convergent subsequence has these limits, the full bounded coefficient vector converges.

Let $c_{a,R}=\ell_a(Uf_R)$. Formula \eqref{eq:detect} gives $|c_{a,R}|\le CR^{\alpha-\alpha_a}$ and the equal-degree vector converges to a nonzero vector. On $\{s(x)<R/32\}$, the correction is exactly $\sum_{a\in I}c_{a,R}dH_a(x)$, since $s(y)>R$ on the support. Outside that region its support lies in $R/32\le s(x)<R/8$, and its $L^p$ norm there is bounded: using \eqref{eq:subtr}, \eqref{eq:mode} and $|f_R|\le CR^{\alpha-1}$, each term is pointwise at most $CR^{\alpha-1}$, while annular volume is $O(R^n)$ and $\alpha-1+n/p=0$. The corrected operator is bounded on this input by Theorem~\ref{thm:main}.

For $\alpha_a<\alpha$, extend the inner truncated term to $M$. The extra exterior $p$th-power norm is bounded by
\[
 C R^{p(\alpha-\alpha_a)}\int_{R/32}^\infty s^{p(\alpha_a-1)+n-1}ds\le C,
\]
because $p(\alpha-1)+n=0$ and $p(\alpha_a-\alpha)<0$. The zero-mode bound in \eqref{eq:mode} is even stronger than $Cs^{-1}$. For $\alpha_a>\alpha$, the inner term itself is bounded in $L^p$ by integrating from $1$ to $R/32$ with the positive exponent $p(\alpha_a-\alpha)$ and again cancelling the prefactor. All strictly lower degree gradients individually belong to strong $L^p$; denote their span by $Z_<$. Consequently
\begin{equation}\label{eq:decomp}
 \mathcal R f_R=z_R+W_R+E_R,\quad z_R\in Z_<,\quad
 W_R=1_{\{s<R/32\}}\sum_{\alpha_a=\alpha}c_{a,R}dH_a,\quad
 \|E_R\|_p\le C.
\end{equation}
The equal-degree combination has $p$th-power norm bounded above and below by positive constants on each sufficiently far complete dyadic annulus inside its support. For the upper use \eqref{eq:mode} and $p(\alpha-1)+n=0$. For the lower, the radial derivative on a rescaled shell converges to $\alpha t^{\alpha-1}$ times the nonzero selected angular combination, in $C^0$ by the mode asymptotics and bounded convergence of coefficients. This provides a uniform lower bound for all large $R$ and every shell beyond a fixed large radius. The number of complete shells is comparable to $\log R$. Thus
\[
 \|W_R\|_p\asymp(\log R)^{1/p}.
\]
After division by $(\log R)^{1/p}$, $W_R$ converges strongly to zero on each fixed compact subset, but its full norm stays bounded away from zero. If its distance to the finite-dimensional space $Z+Z_<$ failed to be bounded away from zero after this normalization, there would be approximants in that space with norm bounded uniformly and error tending to zero along a subsequence. A further subsequence of approximants converges strongly in $L^p$ by finite dimensionality. Its limit is zero on every compact set, hence globally zero, contradicting the norm lower bound. Applying \eqref{eq:decomp} and absorbing $\|E_R\|_p$ proves \eqref{eq:obst}. If $Z\supset Z_<$, choose $z=z_R$ to obtain the matching upper bound. All the outputs in question belong individually to $L^p$ by the compact support of the correction in the output variable and the remainder bound. This proves Theorem~\ref{thm:obst}.

\section*{Declaration of AI assistance}
OpenAI's ChatGPT was used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.


\begin{thebibliography}{9}
\bibitem{CCH} G. Carron, T. Coulhon and A. Hassell, \emph{Riesz transform and $L^p$-cohomology for manifolds with Euclidean ends}, Duke Math. J. \textbf{133} (2006), 59--93. \href{https://doi.org/10.1215/S0012-7094-06-13313-6}{doi:10.1215/S0012-7094-06-13313-6}.
\bibitem{CS} T. Coulhon and A. Sikora, \emph{Gaussian heat kernel upper bounds via the Phragm\'en--Lindel\"of theorem}, Proc. London Math. Soc. (3) \textbf{96} (2008), 507--544. \href{https://doi.org/10.1112/plms/pdm050}{doi:10.1112/plms/pdm050}.
\bibitem{GH} C. Guillarmou and A. Hassell, \emph{Resolvent at low energy and Riesz transform for Schr\"odinger operators on asymptotically conic manifolds. I}, Math. Ann. \textbf{341} (2008), 859--896. \href{https://doi.org/10.1007/s00208-008-0216-5}{doi:10.1007/s00208-008-0216-5}.
\bibitem{GHS} C. Guillarmou and A. Hassell, \emph{Uniform Sobolev estimates for non-trapping metrics}, J. Inst. Math. Jussieu \textbf{13} (2014), 599--632. \href{https://doi.org/10.1017/S1474748013000273}{doi:10.1017/S1474748013000273}.
\bibitem{He} D. He, \emph{Riesz transform on complete Riemannian manifolds via harmonic annihilation}, arXiv:2612.03371v1, 2026.
\end{thebibliography}
\end{document}